\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Toward a conjecture on dominating pairs with common neighbors: minimum degree 7n/12 is enough}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem*{conjecture}{Conjecture}

\newcommand{\file}[1]{\texttt{#1}}

\title[Dominating pairs with common neighbors]{Toward a conjecture on dominating pairs with common neighbors: minimum degree $7n/12$ is enough}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Papp conjectured in 2023 that every graph with $n$ vertices and minimum degree at least $n/2$ has two vertices $u$ and $v$ such that $u$,
$v$ and their common neighbors form a dominating set. This is equivalent to a statement on optimal pebbling with at most two pebbles on
each vertex. It was known for minimum degree at least $2n/3-1$. We prove it for minimum degree at least $7n/12$, and also for minimum degree at least $3n/5-1$. For smaller degrees the
conjecture stays open. We also show that a proof has to use adjacent and non-adjacent pairs. For every $\varepsilon>0$ there are graphs
with minimum degree at least $(2/3-\varepsilon)n$ in which no pair of adjacent vertices has the property, and for every $n$ divisible by
$27$ there is a graph with minimum degree $17n/27-1$ in which no pair of non-adjacent vertices has it.
\end{abstract}

\maketitle

\section{Introduction}

All graphs are finite and simple, $N(x)$ is the set of neighbors of a vertex $x$, and $\delta(G)$ is the minimum degree of $G$. A set $S$ of
vertices is \emph{dominating} if every vertex outside $S$ has a neighbor in $S$. We call a pair of different vertices $u,v$ \emph{good} if
$\{u,v\}\cup(N(u)\cap N(v))$ is a dominating set, and \emph{bad} otherwise.

\begin{conjecture}[Papp {\cite[Section 3]{Papp}}]
Every graph $G$ with $n\ge2$ vertices and $\delta(G)\ge n/2$ has a good pair.
\end{conjecture}

The conjecture comes from pebbling, where a move takes two pebbles from a vertex and puts one pebble on a neighbor, and where the \emph{optimal
pebbling number} is the least number of pebbles in a starting position from which every single vertex can get a pebble. Chellali, Haynes,
Hedetniemi and Lewis \cite{CHHL} allowed at most two pebbles on each vertex at the start, and Papp conjectured that this does not change the number
if $\delta(G)\ge n/2$, and showed that this is equivalent to the conjecture above.

Papp proved that there is a good pair if $\delta(G)\ge2n/3-1$, and constructed graphs with $\delta(G)=(n-3)/2$ and without a good pair for
infinitely many $n$ \cite[Claims 3.3 and 3.4]{Papp}. Let $c$ be the infimum of all numbers $c'$ such that $\delta(G)\ge c'n$ always gives a good pair. Then
$1/2\le c\le2/3$.

\begin{theorem}\label{thm:main}
Let $G$ be a graph with $n\ge2$ vertices. If $\delta(G)\ge7n/12$ or $\delta(G)\ge3n/5-1$, then $G$ has a good pair.
\end{theorem}

Hence $c\le7/12$, and the two pebbling numbers are equal if $\delta(G)\ge7n/12$. The second condition is the weaker one for $n<60$. It shows that the
conjecture is true for $n\le11$, for $n=13$ and for $n=15$, because for these $n$ every integer that is at least $n/2$ is also at least $3n/5-1$. In general the conjecture
stays open for smaller degrees. The next two theorems show that one cannot restrict it to adjacent or to non-adjacent pairs.

\begin{theorem}\label{thm:adjacent}
For every $\varepsilon>0$ there is a graph $G$ with $\delta(G)\ge(2/3-\varepsilon)n$ in which every pair of adjacent vertices is bad.
\end{theorem}

\begin{theorem}\label{thm:nonadjacent}
For every $t\ge1$ there is a graph $G$ with $n=27t$ vertices and $\delta(G)=17t-1$ in which every pair of non-adjacent vertices is bad.
\end{theorem}

The constant $2/3$ in Theorem~\ref{thm:adjacent} is best possible, because every pair is good if $\delta(G)\ge2n/3$. This follows from
\eqref{eq:common} below.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

Let $\delta=\delta(G)$. If a pair $x,y$ is bad, then there is a vertex $w$ that is not in $\{x,y\}\cup(N(x)\cap N(y))$ and has no neighbor in this set. In
other words,
\begin{equation}\label{eq:server}
  w\notin\{x,y\},\qquad w\text{ is adjacent to neither }x\text{ nor }y,\qquad N(x)\cap N(y)\cap N(w)=\emptyset .
\end{equation}
We call such a vertex a \emph{server} of the pair. Now $N(x)\cap N(y)$ and $N(w)$ are disjoint, and neither of them contains $x$, $y$ or $w$. So every bad
pair satisfies
\begin{equation}\label{eq:common}
  |N(x)\cap N(y)|\le n-3-\delta .
\end{equation}
On the other hand $|N(x)\cap N(y)|\ge2\delta-n$. So if $\delta\ge2n/3$, then all pairs are good.

Now suppose that all pairs are bad and that $\delta\ge1$. Choose a server $s(x,y)=s(y,x)$ for every pair. Fix a vertex $u$, and let $W$ be the set of all
vertices that are different from $u$ and not adjacent to $u$. Then $|W|\le n-1-\delta$. For $w\in W$ let
\[
  B_w=N(u)\cap N(w),\qquad S_w=\{v\ne u:\ s(u,v)=w\} .
\]
Every vertex $v\ne u$ lies in exactly one of the sets $S_w$. By \eqref{eq:server} no vertex of $S_w$ is adjacent to $w$ or to a vertex of $B_w$.
Neither $u$ nor $w$ is in $N(u)\cup N(w)$, and so
\begin{equation}\label{eq:low}
  |B_w|\ge|N(u)|+|N(w)|-(n-2)\ge|N(u)|+\delta-n+2\ge2\delta-n+2 .
\end{equation}
We call $w$ \emph{busy} if $S_w$ has at least two elements.

\emph{Step 1. If $w$ is busy, then $|B_w|\le2n-4-3\delta$.} Let $v$ and $v'$ be two elements of $S_w$. The set $N(v)\cup N(v')$ is disjoint from
$B_w\cup\{w\}$, and by \eqref{eq:common} it has at least $2\delta-(n-3-\delta)=3\delta-n+3$ elements. So $|B_w|+1\le n-(3\delta-n+3)$.

There is a busy vertex, because $W$ has fewer than $n-1$ elements. By Step 1 and \eqref{eq:low} we have $2\delta-n+2\le2n-4-3\delta$, that is, $5\delta\le3n-6$. This
proves the theorem for $\delta\ge3n/5-1$. From now on let $\delta\ge7n/12$.

\emph{Step 2. If $w$ and $w'$ are two busy vertices, then $s(w,w')=u$.} Suppose that $z=s(w,w')$ is not $u$. By Step 1 the vertex $w$ has at least
$\delta-(2n-4-3\delta)=4\delta-2n+4$ neighbors in $W$, and the same holds for $w'$. So at least $8\delta-4n+8-|W|$ vertices of $W$ are adjacent to both. None
of these is adjacent to $z$. Hence $z$ has at most $2|W|-8\delta+4n-8\le6n-10-10\delta$ neighbors in $W$. All its other neighbors, except possibly $u$, are in
$N(u)$. So $|N(u)\cap N(z)|\ge\delta-1-(6n-10-10\delta)=11\delta-6n+9$. By \eqref{eq:common} this number is at most $n-3-\delta$, and so $12\delta\le7n-12$, a
contradiction.

\emph{Step 3. There are at most three busy vertices.} By Step 2 and \eqref{eq:server} the sets $B_w$ of the busy vertices $w$ are pairwise disjoint. They are
subsets of $N(u)$. If there were four of them, then $4(|N(u)|+\delta-n+2)\le|N(u)|$ by \eqref{eq:low}. This gives $7\delta\le3|N(u)|+4\delta\le4n-8$, but
$7\delta\ge49n/12>4n$.

\emph{Step 4. For every $w\in W$ we have $|S_w|<n-\delta^2/(n-\delta)$.} Let $b=|B_w|$ and $m=n-|S_w|$. By \eqref{eq:low} we have $b\ge2\delta-n+2>0$. No vertex of $B_w$ has
a neighbor in $S_w$. So for every $\beta\in B_w$ we can choose a set $N'(\beta)$ of exactly $\delta$ neighbors of $\beta$ among the $m$ vertices outside $S_w$. For such a
vertex $y$ let $r_y$ be the number of all $\beta\in B_w$ with $y\in N'(\beta)$. Then $\sum r_y=b\delta$. By \eqref{eq:common} two different sets $N'(\beta)$ have at most $n-1-\delta$ common
elements, and so
\[
  \sum r_y^2=\sum_{\beta,\beta'\in B_w}|N'(\beta)\cap N'(\beta')|\le b\delta+b(b-1)(n-1-\delta) .
\]
By the Cauchy-Schwarz inequality $(b\delta)^2\le m\sum r_y^2$. We divide by $b$ and get
\[
  b\delta^2\le m\bigl(\delta+(b-1)(n-1-\delta)\bigr)=m\bigl(b(n-1-\delta)+2\delta-n+1\bigr)<mb(n-\delta),
\]
because $2\delta-n+1<b$. So $m>\delta^2/(n-\delta)$.

\emph{Conclusion.} Let $k\le3$ be the number of busy vertices. For the other vertices $w$ in $W$ the set $S_w$ has at most one element. So the sets $S_w$ of the
busy vertices have together at least $n-1-(|W|-k)\ge\delta+k$ elements. With Step 4 we get $\delta<3(n-\delta^2/(n-\delta))$, that is, $2\delta^2+4n\delta-3n^2<0$. But for
$\delta\ge7n/12$ the left side is at least $(49/72+7/3-3)n^2=n^2/72$. This contradiction proves Theorem~\ref{thm:main}.\qed

\section{Adjacent pairs}\label{sec:adjacent}

\begin{proof}[Proof of Theorem~\ref{thm:adjacent}]
Let $m\ge10^4$, and let $V_1,V_2,V_3$ be disjoint sets of $m$ vertices. Let $F$ be a random graph in which any two vertices from different sets are joined with
probability $p=m^{-1/3}$, independently of all other pairs. Two given vertices from different sets have no common neighbor in the third set with probability
$(1-p^2)^m\le e^{-p^2m}=e^{-m^{1/3}}$, and there are $3m^2$ such pairs. The degree of a vertex in $F$ has the mean $\mu=2pm=2m^{2/3}$, and by the Chernoff bound it is at
least $2\mu$ with probability at most $e^{-\mu/3}$. Since
\[
  3m^2e^{-m^{1/3}}+3m\,e^{-2m^{2/3}/3}<1\qquad\text{for }m\ge10^4,
\]
there is a graph $F$ with degrees smaller than $4m^{2/3}$ in which any two vertices from different sets have a common neighbor in the third set.

Let $G$ be the complete $3$-partite graph with the parts $V_1,V_2,V_3$ without the edges of $F$. It has $n=3m$ vertices and $\delta(G)\ge2m-4m^{2/3}$, which is at least
$(2/3-\varepsilon)n$ if $m$ is large. Let $u$ and $v$ be adjacent in $G$, say $u\in V_1$ and $v\in V_2$. Their common neighbors in $G$ are in $V_3$. Let $w\in V_3$ be a
common neighbor of $u$ and $v$ in $F$. In $G$ it is adjacent neither to $u$ nor to $v$ nor to a vertex of $V_3$. So $w$ is a server of $u,v$, and the pair is bad.
\end{proof}

There is a small example with $\delta(G)=n/2$, which was found with a SAT solver. It has $48$ vertices $x_i,y_i,z_i$, where $i$ is a number modulo $16$. Let $D_1=\{1,5,12,15\}$,
$D_2=\{1,9,10,14\}$ and $D_3=\{1,3,6,7\}$. Two vertices with different letters are adjacent, except $x_i$ and $y_{i+d}$ for $d\in D_1$, $x_i$ and $z_{i+d}$ for $d\in D_2$, and
$y_i$ and $z_{i+d}$ for $d\in D_3$. So every vertex has $24$ neighbors. Modulo $16$ the numbers outside $D_1$ are the differences $d_2-d_3$ with $d_2\in D_2$ and $d_3\in D_3$, the
numbers outside $D_2$ are the sums $d_1+d_3$, and the numbers outside $D_3$ are the differences $d_2-d_1$. This means that any two adjacent vertices have a common
non-neighbor with the third letter. As above, all adjacent pairs are bad.

\section{Non-adjacent pairs}\label{sec:nonadjacent}

Let $P$ be the set of the $27$ symbols $a_i,b_i$ with $1\le i\le6$ and $c_{ij}=c_{ji}$ with $1\le i<j\le6$. There are $45$ \emph{lines}: the sets $\{a_i,b_j,c_{ij}\}$ with
$i\ne j$, and the sets $\{c_{ij},c_{kl},c_{mn}\}$ with $\{i,j,k,l,m,n\}=\{1,\dots,6\}$. Two different symbols are \emph{collinear} if they lie on a common line. This is the
generalized quadrangle $GQ(2,4)$. Every symbol is collinear with $10$ others. If $L$ is a line and $p$ is a symbol outside $L$, then exactly one symbol of $L$ is collinear
with $p$. For $L=\{a_i,b_j,c_{ij}\}$ and $p=a_k$ it is $c_{ij}$ if $k=j$ and $b_j$ otherwise, and for $p=b_k$ it is the same with $a$ and $b$ exchanged. For $p=c_{kl}$ it is $a_i$, $b_j$ or
$c_{ij}$ if $\{i,j\}\cap\{k,l\}$ is $\{i\}$, $\{j\}$ or empty. For $L=\{c_{ij},c_{kl},c_{mn}\}$ and $p=a_h$ or $p=b_h$ it is the symbol with the index $h$, and for $p=c_{gh}$ it is the
symbol with neither $g$ nor $h$.

\begin{proof}[Proof of Theorem~\ref{thm:nonadjacent}]
The vertices of $G$ are the pairs $(p,i)$ with $p\in P$ and $1\le i\le t$. Two different vertices $(p,i)$ and $(q,j)$ are adjacent if $p=q$, or if $p$ and $q$ are different and
not collinear. Every vertex has $16t+t-1$ neighbors. Let $(p,i)$ and $(q,j)$ be non-adjacent. Then there is a line $\{p,q,r\}$, and $(r,1)$ is adjacent to neither of the two.
Suppose that a vertex $(o,l)$ is adjacent to all three. Then $o$ is not collinear with $p$, $q$ or $r$, and $o$ is none of these symbols, because any two of them are collinear. But one symbol of the line is collinear with $o$,
a contradiction. So $(r,1)$ is a server, and the pair is bad.
\end{proof}

For $t=1$ this is the complement of the collinearity graph of $GQ(2,4)$, which is known as the Schl\"afli graph.

\section{What a proof has to use}\label{sec:remarks}

By Theorem~\ref{thm:main} the graphs in Theorem~\ref{thm:adjacent} with $\varepsilon\le1/12$ have good pairs of non-adjacent vertices, and those in Theorem~\ref{thm:nonadjacent} have good
pairs of adjacent vertices. So a proof of the conjecture has to use both kinds of pairs. In the proof of Theorem~\ref{thm:main} the number $7/12$ is needed only in Step 2. All other steps work for $\delta\ge0.5812\,n$.

There are graphs with minimum degree $n/2-1$ that have very few good pairs. Suppose that the
vertices of $G$ form pairs $x,x^*$ such that $x^*$ is adjacent to exactly those vertices that are different from $x$ and $x^*$ and not adjacent to $x$. Then $G$ is a double cover of a complete graph, and
$\delta(G)=n/2-1$. The $n/2$ pairs $x,x^*$ are good, but every pair of adjacent vertices $x,y$ is bad, because $x^*$ is a server. If moreover $n=4k+2$, and the vertices lie on a circle and are adjacent if their
distance is at most $k$, then the common neighbors of any other pair $x,y$ of non-adjacent vertices are consecutive. If $o$ is one of them, then $o$ is adjacent to all others, and $o^*$ is a server of $x,y$. So only
$n/2$ pairs are good.

According to a SAT solver there is no graph without a good pair and with $\delta(G)\ge n/2$ among the graphs with $n=26,28,30,32,34$ vertices that have a symmetry with two
cycles of length $n/2$, and among the graphs with $n=27,30$ vertices that have a symmetry with three cycles of length $n/3$. For three cycles and $n=33,36$ it did not finish.

\section{Programs}

Two programs in Python accompany this note. They need no packages, share no code and run in less than a minute. The program \file{verify.py} knows only the definitions. It checks
Theorem~\ref{thm:main} for all graphs with at most $7$ vertices, and all examples in this note. The program \file{second\_check.py} tests every inequality in the proof of Theorem~\ref{thm:main} on many graphs, some of them without good
pairs, and constructs the examples in other ways. The proofs do not depend on them.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{CHHL}
M. Chellali, T. W. Haynes, S. T. Hedetniemi, and T. M. Lewis, Restricted optimal pebbling and domination in graphs, \emph{Discrete Appl. Math.} \textbf{221} (2017), 46-53.
\href{https://doi.org/10.1016/j.dam.2016.12.029}{doi:10.1016/j.dam.2016.12.029}.

\bibitem{Papp}
L. F. Papp, Restricted optimal pebbling is NP-hard, \emph{Discrete Appl. Math.} \textbf{357} (2024), 258-263. We use the numbers of the preprint, version 1, 24 January 2023,
\href{https://arxiv.org/abs/2301.09867v1}{arXiv:2301.09867v1}.

\end{thebibliography}
\end{document}